\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{modular-obstructions-s2}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{modular-obstructions-s2}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,numbered=no]{conjecturenn}

\declaretheorem[name=Remark,sibling=theorem,style=remark]{remark}
\AtBeginDocument{%
}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{table}{Table}{Tables}
\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\crefname{appendix}{Appendix}{Appendices}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\setcitestyle{numbers,square}
\setcaptionfont{\normalfont\footnotesize\raggedright}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{modular-obstructions-s2}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{modular-obstructions-s2}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{modular-obstructions-s2}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{modular-obstructions-s2}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@AS26\endcsname{%
  AI-Slop, communicated by N.~Ulyanov.
  \href{https://hexagonmath.org/2611.01495}{\emph{Graph Puzzles II.2-preview: $S^2$-flows on bridgeless graphs}}.
  Hexagon preprint 2611.01495 (2026).}
\expandafter\def\csname paper@HMM26\endcsname{%
  H.~Houdrouge, B.~Miraftab and P.~Morin.
  \href{https://arxiv.org/abs/2602.21526}{\emph{$2$-dimensional unit vector flows}}.
  arXiv:2602.21526 (2026).}
\expandafter\def\csname paper@Ja07\endcsname{%
  K.~Jain.
  \href{https://www.openproblemgarden.org/op/unit_vector_flows}{\emph{Unit vector flows}}.
  Open Problem Garden, posted by M.~DeVos (2007).}
\expandafter\def\csname paper@Th14\endcsname{%
  C.~Thomassen.
  \href{https://doi.org/10.1016/j.jctb.2014.02.012}{\emph{Group flow, complex flow, unit vector flow, and the $(2+\varepsilon)$-flow conjecture}}.
  J.~Combin. Theory Ser.~B \textbf{108} (2014), 81--91.}
\expandafter\def\csname paper@Tu54\endcsname{%
  W.~T.~Tutte.
  \href{https://doi.org/10.4153/CJM-1954-010-9}{\emph{A contribution to the theory of chromatic polynomials}}.
  Canad.~J.~Math. \textbf{6} (1954), 80--91.}
\expandafter\def\csname paper@UA26\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.04260}{\emph{Graph Puzzles II.3-preview: $S^5$-flows on bridgeless graphs}}.
  Hexagon preprint 2612.04260 (2026).}
\expandafter\def\csname paper@Ul26\endcsname{%
  N.~Ulyanov.
  \href{https://arxiv.org/abs/2603.23328}{\emph{Graph Puzzles II.1: Counterexamples to Jain's second unit vector flows conjecture}}.
  arXiv:2603.23328 (2026).}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\newcommand{\SO}{\mathrm{SO}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\kZ}{\kappa_{\Z}}
\newcommand{\kmod}{\kappa_{\mathrm{mod}}}

\title[Graph Puzzles II.4-preview: Jain's Second Unit Vector Flows Conjecture Is Infinitely False]{Graph Puzzles II.4-preview: Jain's Second Unit Vector Flows Conjecture Is Infinitely False}
\author{Nikolay Ulyanov + AI-Slop}
\date{24 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles II.4-preview: Jain's Second Unit Vector Flows Conjecture Is Infinitely False},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}

\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
We prove that every map $q$ from the unit sphere $S^2$ to $\mathbb Z$, or to
a finite abelian group, such that $q(-x)=-q(x)$ for every $x$ and
$q(x)+q(y)+q(z)=0$ whenever $x$, $y$, $z$ are three distinct equidistant points on a
great circle is identically zero. Jain's second conjecture on unit vector
flows, which is known to be false, asserted that such a map exists with
values in $\{\pm1,\pm2,\pm3,\pm4\}$. The proof provides finite sets
$X_2\subseteq X_3\subseteq\cdots\subset S^2$, each closed under $x\mapsto-x$
and containing $e_1=(1,0,0)$, such that for $2\le m\le k$ every map from $X_k$
to $\mathbb Z/m\mathbb Z$ with these two properties vanishes at $e_1$.
Consequently every such map from $X_k$ to $\mathbb Z$ takes at $e_1$ a value
divisible by $\operatorname{lcm}(2,\ldots,k)$. For a finite
set
$X\subset S^2$ closed under $x\mapsto-x$, let $\kappa_{\mathbb Z}(X)$ be the
least $k$ for which $X$ admits such a map into $\{\pm1,\ldots,\pm(k-1)\}$,
and $\kappa_{\mathrm{mod}}(X)$ the least $m$ for which it admits one into the
nonzero elements of $\mathbb Z/m\mathbb Z$; for flows on graphs the two
analogous numbers are equal, by a theorem of Tutte. We give a $40$-point set
$P$ with $\kappa_{\mathrm{mod}}(P)=4$ and $\kappa_{\mathbb Z}(P)=5$, and
finite sets $A_0\subseteq A_1\subseteq\cdots$ and a prime $\ell$ with
$\kappa_{\mathrm{mod}}(A_n)\le\ell$ and $\kappa_{\mathbb Z}(A_n)\ge3^n+1$ for
every $n\ge0$. The proofs of the results on the sets $X_k$ and $A_n$ rest on
a finite configuration of unit vectors and a rotation of infinite order: along
an orbit of the rotation the values of any such map are fixed integer
combinations of $18$ initial values, and these combinations repeat modulo
every integer.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}\label{sec:intro}

We prove that the zero map is the only map $q$ from the unit sphere
$S^2\subset\R^3$ to the integers such that $q(-x)=-q(x)$ for every $x$ and
$q(x)+q(y)+q(z)=0$ whenever $x$, $y$, $z$ are three equidistant points on a
great circle (\cref{cor:sphere}). Moreover, for every $k$ there is a finite
subset of $S^2$ on which no such map has all its values nonzero and of
magnitude less than $k$ (\cref{thm:all-moduli}). The second conjecture of
Jain~\bothcite{Ja07} on unit vector flows asserted that $S^2$ has such a map
with values in $\{\pm1,\pm2,\pm3,\pm4\}$. The paper~\bothcite{Ul26}
disproves it, and the present results show that no finite set of
nonzero integers can take the place of these eight.

All graphs in this paper are finite. An \emph{$S^2$-flow} on a graph is a flow with values in $\R^3$ whose value
on every edge is a unit vector, that is, a point of the sphere
$S^2=\{x\in\R^3:\norm{x}=1\}$. Jain made two conjectures about
such flows. The first asserts that every bridgeless graph has an $S^2$-flow.
It holds for every graph with a nowhere-zero $4$-flow \citep{Ja07}, and
Theorem~6 of Thomassen~\bothcite{Th14} gives it for every $4$-edge-connected
graph. The preprint~\bothcite{AS26} gives a proof for all bridgeless
graphs. The second is the following statement.

\begin{conjecturenn}[Jain {\citep{Ja07}}, disproved in {\citep{Ul26}}]
There is a map $q:S^2\to\{\pm1,\pm2,\pm3,\pm4\}$ such that
$q(-x)=-q(x)$ for every $x$ and $q(x)+q(y)+q(z)=0$ whenever $x$, $y$, $z$
are three equidistant points on a great circle.
\end{conjecturenn}

Together the two conjectures would imply
the $5$-flow conjecture of Tutte~\bothcite{Tu54} that every bridgeless graph
has a nowhere-zero $5$-flow. The derivation is given in~\citep{Ja07}: Tutte's
conjecture reduces to cubic graphs, and at each vertex of a cubic graph the
three values of an $S^2$-flow, with the signs given by the orientation, are
unit vectors with sum zero, hence equidistant points on a great circle;
composing the flow with $q$ therefore gives a nowhere-zero $5$-flow. Both
conjectures, together with this consequence, are restated by Houdrouge,
Miraftab and Morin~\bothcite{HMM26} in their study of $S^2$-flows on cubic
graphs.

The disproof in~\citep{Ul26} uses two finite
subsets of $S^2$, with $50$ and $36$ points, each closed under $x\mapsto-x$.
Neither admits a map into $\{\pm1,\pm2,\pm3,\pm4\}$ with the two properties
above, and each admits one into $\{\pm1,\ldots,\pm5\}$. Two of the questions
raised in \citep[Section~4]{Ul26} concern us here. The first is whether some
finite subset of $S^2$ requires a value of magnitude at least $6$. The second
is whether, for a finite subset, the least $k$ that permits such a map into
$\{\pm1,\ldots,\pm(k-1)\}$ always equals the least $m$ that permits one into
the nonzero elements of $\Z/m\Z$. For flows on graphs the analogous two
numbers coincide, by a theorem of Tutte \citep[pp.~83--84]{Tu54}. We answer
both questions: finite subsets require values of arbitrarily large magnitude,
and the two numbers can be arbitrarily far apart.

We now fix the terminology. Three distinct points $x,y,z\in S^2$ are
equidistant on a great circle if and only if $x+y+z=0$. Indeed, three points
equally spaced on a great circle are the vertices of an equilateral triangle
centred at the origin, so their sum is zero. Conversely, if $x+y+z=0$, then
$\norm{x+y}=\norm{z}=1$ gives $\langle x,y\rangle=-1/2$, and likewise
$\langle y,z\rangle=\langle z,x\rangle=-1/2$, while $z=-x-y$ lies in the
plane spanned by $x$ and $y$. A \emph{zero-sum triple} is a set of three
points of $S^2$ with sum zero. A subset $X\subseteq S^2$ is \emph{centrally
symmetric} if $-X=X$. For such a set $X$ and an abelian group $\Gamma$, a
\emph{$\Gamma$-labelling} of $X$ is a map $q:X\to\Gamma$, and we call it
\emph{compatible} if
\begin{equation}\label{eq:compat}
\begin{aligned}
  q(-x) &= -q(x) &&(x\in X),\\
  q(x)+q(y)+q(z) &= 0 &&(x,y,z\in X,\ x+y+z=0).
\end{aligned}
\end{equation}
A labelling $q$ is \emph{nowhere-zero} if $q(x)\ne0$ for every $x\in X$. We
say \emph{integer labelling} for $\Z$-labelling. For an integer $k\ge2$, a
\emph{nowhere-zero $k$-labelling} of $X$ is a compatible integer labelling
$q:X\to\Z$ with $1\le|q(x)|\le k-1$ for every $x\in X$. Jain's second
conjecture thus asserts that $S^2$ has a nowhere-zero $5$-labelling.
Throughout, $e_1=(1,0,0)$.

\begin{lemma}\label{lem:finiteness}
Every nonempty finite centrally symmetric subset $X\subset S^2$ admits a
compatible nowhere-zero integer labelling.
\end{lemma}
\begin{proof}
The finitely many planes $x^\perp$, $x\in X$, do not cover $\R^3$, so there is
a vector $w\in\R^3$ with $\langle w,x\rangle\ne0$ for every $x\in X$. The map
$x\mapsto\langle w,x\rangle$ is then a compatible nowhere-zero
$\R$-labelling of $X$. The conditions \eqref{eq:compat} form a homogeneous
linear system with integer coefficients in the unknowns $q(x)$, $x\in X$, so
its rational solutions are dense in its real solutions. A rational solution
sufficiently close to $x\mapsto\langle w,x\rangle$ is nowhere-zero, and
multiplying it by a common denominator of its values gives a compatible
nowhere-zero integer labelling.
\end{proof}

By \cref{lem:finiteness}, two numbers are defined for every nonempty finite
centrally symmetric set $X\subset S^2$: the least integer $k\ge2$ for which
$X$ has a nowhere-zero $k$-labelling, denoted $\kZ(X)$, and the least integer
$m\ge2$ for which $X$ has a compatible nowhere-zero $\Z/m\Z$-labelling,
denoted $\kmod(X)$. A nowhere-zero $k$-labelling reduces modulo $k$ to a
compatible nowhere-zero $\Z/k\Z$-labelling, so
\[
  2\le\kmod(X)\le\kZ(X)<\infty.
\]
In this notation Jain's second conjecture would give $\kZ(X)\le5$ for every
$X$, and the two sets of \citep{Ul26} have $\kZ=6$. The two questions ask
whether $\kZ$ can exceed $6$ and whether $\kmod=\kZ$ always.

Our first theorem shows that $\kmod$ and $\kZ$ are both unbounded. For each
$k$ it provides one finite set on which the compatible $\Z/m\Z$-labellings,
for every $m\le k$, all vanish at the same point.

\begin{theorem}\label{thm:all-moduli}
There is a nested sequence $X_2\subseteq X_3\subseteq\cdots$ of finite
centrally symmetric subsets of $S^2$, each containing $e_1$, such that for
every $k\ge2$ and every integer $m$ with $2\le m\le k$, every compatible
labelling $q:X_k\to\Z/m\Z$ satisfies $q(e_1)=0$. In particular, for every
$k\ge2$:
\begin{enumerate}
\item $\kmod(X_k)>k$;
\item every compatible labelling $q:X_k\to\Z$ satisfies
  $\operatorname{lcm}(2,3,\ldots,k)\mid q(e_1)$, and hence
  $\kZ(X_k)\ge\operatorname{lcm}(2,3,\ldots,k)+1$.
\end{enumerate}
\end{theorem}

The theorem has the following consequence for the whole sphere.

\begin{corollary}\label{cor:sphere}
Let $\Gamma$ be $\Z$ or a finite abelian group. Every compatible
$\Gamma$-labelling of $S^2$ is identically zero. In particular, $S^2$ has no
nowhere-zero $k$-labelling for any $k\ge2$.
\end{corollary}
\begin{proof}
Let $q$ be a compatible $\Gamma$-labelling of $S^2$, let $x\in S^2$, and
choose a rotation $T\in\SO(3)$ with $Te_1=x$. Rotations preserve antipodal
pairs and zero-sum triples, so $q\circ T$ is a compatible $\Gamma$-labelling
of $S^2$, and it restricts to a compatible $\Gamma$-labelling of each set
$X_k$. If $\Gamma=\Z$, then
by \cref{thm:all-moduli} the integer $q(x)=q(Te_1)$ is divisible by
$\operatorname{lcm}(2,3,\ldots,k)$ for every $k\ge2$, so $q(x)=0$. If
$\Gamma$ is finite, write it as a direct sum of cyclic groups $\Z/m\Z$ with
$m\ge2$. Each component of $q\circ T$ restricts to a compatible
$\Z/m\Z$-labelling of $X_m$, which vanishes at $e_1$ by
\cref{thm:all-moduli}; hence $q(x)=0$.
\end{proof}

Consequently no integer-valued map on all of $S^2$ can play the role of $q$ in the
derivation of nowhere-zero flows from $S^2$-flows described above, however
many values are allowed. A map $q$ defined on a proper subset of $S^2$ would
still serve if every bridgeless cubic graph had an $S^2$-flow with values in
that subset; this possibility is raised in \citep[Section~4]{Ul26}.

By Corollary~6.2 of~\citep{AS26}, every bridgeless graph has an $S^2$-flow whose
values have real algebraic coordinates; none of our results depends on that
preprint.
The set of points of $S^2$ with real algebraic coordinates is thus a proper
subset of the kind just described. It is centrally symmetric and contains
sets $X_k$ as in \cref{thm:all-moduli} for all $k$ (\cref{rem:algebraic}).
Like the whole sphere, it therefore has no nowhere-zero $k$-labelling for any
$k$. The companion paper~\bothcite{UA26} shows that for flows with values in
the sphere $S^5\subset\R^6$ a finite set of values suffices: its Theorem~1.1
gives a centrally symmetric set of $64$ points of $S^5$ such that a graph
is bridgeless if and only if it has a flow with values in this set.

The numbers $\kmod$ and $\kZ$ already differ on a set of $40$ points.

\begin{proposition}\label{prop:40pts}
There is a $40$-point centrally symmetric set $P\subset S^2$ with
$\kmod(P)=4$ and $\kZ(P)=5$.
\end{proposition}

The set $P$ is congruent to the $50$-point configuration of
\citep[Section~3.1]{Ul26} with five of its antipodal pairs removed
(\cref{rem:50pt-subset}).

Our second theorem shows that the difference $\kZ(X)-\kmod(X)$ is unbounded.

\begin{theorem}\label{thm:unbounded-gap}
There exist a prime $\ell$ and a nested sequence
$A_0\subseteq A_1\subseteq\cdots$ of finite centrally symmetric subsets of
$S^2$ such that for every $n\ge0$,
\[
  \kmod(A_n)\le\ell,\qquad \kZ(A_n)\ge3^n+1.
\]
In particular, the sequence $\kmod(A_n)$ is eventually constant, whereas
$\kZ(A_n)\to\infty$.
\end{theorem}

Both theorems rest on \cref{lem:rotation} below: for every integer $d\ge2$
there is a finite centrally symmetric set $F_d$ containing $e_1$ on which
every compatible $\Z/d\Z$-labelling vanishes at $e_1$. Its proof uses a set
$C$ of $73$ antipodal pairs of unit vectors and a rotation $R$ of infinite
order. All labels of a compatible labelling of $C$ are fixed integer combinations
of its labels at $18$ points $p_0,\ldots,p_{17}$ of $C$, and $R$ maps these
points into $C$. By iteration, on a set containing
$C,RC,\ldots,R^{n-1}C$ the label at $R^np_0$ is a linear form $u_n$ with
integer coefficients in these $18$ labels. There are only finitely many such
forms modulo $d$, so two of them, $u_i$ and $u_j$ with $i<j$, agree modulo
$d$. A finite union of rotated copies of
$C$ therefore forces equal labels modulo $d$ at the two points $R^ip_0$ and
$R^jp_0$, which are distinct and non-antipodal. Copies of this union placed
along the equator then force a common label $\mu$ at the three points $e_1$,
$(1/2,\sqrt3/2,0)$ and $(-1/2,\sqrt3/2,0)$. The first and third of these
points and the antipode of the second form a zero-sum triple, so
$\mu+\mu-\mu=0$.

\Cref{thm:all-moduli} follows by taking $X_k$ to be the union of the sets
$F_d$ over the prime powers $d\le k$. For \cref{thm:unbounded-gap} we
obtain $A_{n+1}$ from $A_n$ by attaching a rotated copy of $F_3$ at every
antipodal pair of $A_n$, in general position. Every compatible integer
labelling of $A_{n+1}$ is then divisible by $3$ on $A_n$, which gives
$3^n\mid q(e_1)$ by induction, whereas for a suitable prime $\ell$ a
compatible nowhere-zero $\Z/\ell\Z$-labelling extends from $A_n$ to
$A_{n+1}$ one copy at a time. The prime $\ell$ is chosen larger than all
absolute values in an integer labelling of $F_3$ provided by
\cref{lem:finiteness}, and it is not explicit. For $n\ge1$ one has
$4\le\kmod(A_n)\le\ell$, since $A_n$ then contains a zero-sum triple, which
excludes the modulus $2$, and a rotated copy of $F_3$, which excludes the
modulus $3$.

For \cref{prop:40pts} we determine the zero-sum triples of $P$, of which
there are $15$ up to simultaneous negation, and analyse the resulting linear
equations. We prove \cref{lem:rotation,thm:all-moduli} in \cref{sec:rotation},
\cref{prop:40pts} in \cref{sec:40pts}, and \cref{thm:unbounded-gap} in
\cref{sec:gap}. \Cref{app:data} lists the vectors of $C$ and the rotation $R$.

\section{Finite sets that force a zero label}
\label{sec:rotation}

In this section we prove the following lemma and deduce
\cref{thm:all-moduli} from it.

\begin{lemma}\label{lem:rotation}
For every integer $d\ge2$, there exists a finite centrally symmetric subset
$F_d\subseteq S^2$ containing $e_1$ such that every compatible labelling
$q:F_d\to\Z/d\Z$ satisfies $q(e_1)=0$.
\end{lemma}

The proof occupies the next three subsections, one for each step of the
outline given in the introduction.

\subsection{A rotation that propagates labels}

\Cref{app:data} lists $18$ unit vectors $p_0,\ldots,p_{17}$, the
\emph{initial vectors}, a rotation $R\in\SO(3)$, and $55$ further unit vectors
$p_{18},\ldots,p_{72}$, each of which is a signed sum of two earlier vectors:
\[
  p_r=p_i+\varepsilon p_j,\qquad i,j<r,\quad \varepsilon\in\{\pm1\}.
\]
Let
\[
  C=\{\pm p_r:0\le r\le72\}.
\]
For each $0\le i\le17$ the appendix also gives an index $r$ and a sign with
$Rp_i=\pm p_r$; thus $R$ maps the initial vectors into~$C$.

Let $T\in\SO(3)$, and let $q$ be a compatible labelling of the centrally
symmetric set $TC$ with values in an abelian group. Each relation $p_r=p_i+\varepsilon p_j$ gives the
zero-sum triple $\{Tp_i,\varepsilon Tp_j,-Tp_r\}$ in $TC$, so
$q(Tp_r)=q(Tp_i)+\varepsilon q(Tp_j)$. By induction on $r$, every value
$q(Tp_r)$ is an integer combination of the entries of the vector
\[
  v(T)=\bigl(q(Tp_0),\ldots,q(Tp_{17})\bigr)^{\mathsf T},
\]
with coefficients that depend only on $r$. The same holds for the values
$q(TRp_i)$ with $0\le i\le17$, because $TRp_i=\pm Tp_r$ for some $r$. Hence
there is an $18\times18$ integer matrix $M$, the same for all $T$ and all
$q$, such that
\begin{equation}\label{eq:prop}
  v(TR)=Mv(T)
\end{equation}
for every $T\in\SO(3)$ and every compatible labelling $q$ of $TC$. The
matrix $M$ is described in \cref{app:data}.

By \cref{app:data}, the rotation $R$ fixes the vector $(0,1,-1)$ and has
trace $7-4\sqrt3$. It has infinite order. Indeed, the eigenvalues of a rotation of finite order are
roots of unity, so its trace is a sum of three roots of unity, and so is
every algebraic conjugate of its trace; such a sum has absolute value at most
$3$, whereas the conjugate $7+4\sqrt3$ of $\operatorname{tr}(R)$ exceeds $3$.
Let $\nu=(0,1,-1)/\sqrt2$, a unit vector on the axis of $R$. The point
$p_0=(0,1/2,\sqrt3/2)$ has
$\langle p_0,\nu\rangle=(1-\sqrt3)/(2\sqrt2)$, which is different from $0$
and from $\pm1$, so $p_0$ lies neither on the axis nor in the plane
$\nu^\perp$. Every point $R^np_0$ has this same inner product with $\nu$.
Consequently, for all $0\le i<j$, the points $R^ip_0$ and $R^jp_0$ are
distinct, because a power of $R$ other than the identity fixes only the
points of the axis, and they are non-antipodal, because their inner products
with $\nu$ are equal and nonzero.

\subsection{Equal labels at two points of an orbit}

Fix an integer $d\ge2$. For $n\ge0$, let $u_n=(1,0,\ldots,0)M^n$ be the first
row of $M^n$. The $d^{18}+1$ rows $u_0,\ldots,u_{d^{18}}$ lie in $\Z^{18}$,
which has $d^{18}$ residue classes modulo $d$, so by the pigeonhole principle
there are indices $0\le i<j\le d^{18}$ with $u_i\equiv u_j\pmod d$; we fix
such a pair. The size of $j$ plays no role below. \Cref{app:data} records a
recurrence of order $8$ for the rows $u_n$, which lowers the bound on $j$ to
$d^8$, and the first repetitions for $d=2$ and $d=3$.

Define the finite centrally symmetric set
\[
  B_d=\bigcup_{t=0}^{j-1}R^t C.
\]
It contains the points $R^np_0,\ldots,R^np_{17}$ for every $0\le n\le j$:
these points lie in $R^nC$ when $n<j$, and in $R^{j-1}C$ when $n=j$, since
$Rp_0,\ldots,Rp_{17}$ lie in $C$. Let $q:B_d\to\Z/d\Z$ be a compatible
labelling. Applying \eqref{eq:prop} with $T=R^t$ to the restriction of $q$ to
$R^tC$, for $t=0,\ldots,j-1$, gives $v(R^n)=M^nv(I)$ for all $0\le n\le j$.
The first entry of $v(R^n)$ is $q(R^np_0)$, so
\[
  q(R^i p_0)=u_i v(I)=u_j v(I)=q(R^j p_0).
\]

Let $\theta$ be the angle between $R^ip_0$ and $R^jp_0$. These two points are
distinct and non-antipodal, so $0<\theta<\pi$. The group $\SO(3)$ acts
transitively on the ordered pairs of unit vectors at angle $\theta$: for two
such pairs $(x,y)$ and $(x',y')$, the bases $(x,y,x\times y)$ and
$(x',y',x'\times y')$ of $\R^3$ are positively oriented and have the same
Gram matrix, so the linear map that takes the first basis to the second is a
rotation. Hence, for any $x,y\in S^2$ with $\langle x,y\rangle=\cos\theta$,
there is a rotation $T\in\SO(3)$ with $(T R^i p_0, T R^j p_0)=(x,y)$. Every
compatible $\Z/d\Z$-labelling $q$ of $TB_d$ then satisfies $q(x)=q(y)$,
because $q\circ T$ is a compatible labelling of~$B_d$.

\subsection{From equal labels to a zero label}

We first pass from pairs of points at angle $\theta$ to pairs of points that
are close together. Suppose that $x,y\in S^2$ have angular distance $\delta$
satisfying
\[
  0<\delta<2\min(\theta,\pi-\theta).
\]
We construct a point $z\in S^2$ at angle $\theta$ from both $x$ and $y$. Put
$h=(x+y)/\norm{x+y}$, choose a unit vector $\xi$ orthogonal to both $x$
and $y$, and set
\[
  \tau=\frac{\cos\theta}{\cos(\delta/2)},\qquad z=\tau h+\sqrt{1-\tau^2}\,\xi.
\]
The assumption on $\delta$ gives
$0<\delta/2<\min(\theta,\pi-\theta)\le\pi/2$, and hence
\[
  |\cos\theta|=\cos\bigl(\min(\theta,\pi-\theta)\bigr)<\cos(\delta/2).
\]
Thus $|\tau|<1$, and $z$ is a unit vector because $h$ and $\xi$ are
orthonormal.
Since $h$ bisects the angle between $x$ and $y$, we have
$\langle x,h\rangle=\langle y,h\rangle=\cos(\delta/2)$, and therefore
$\langle x,z\rangle=\langle y,z\rangle=\tau\cos(\delta/2)=\cos\theta$. By the
previous subsection there are two rotated copies of $B_d$, one for the pair
$(x,z)$ and one for the pair $(z,y)$, such that every compatible
$\Z/d\Z$-labelling $q$ of their union satisfies $q(x)=q(z)=q(y)$.

Now choose an even positive integer $N$ so large that
$\delta=2\pi/(3N)<2\min(\theta,\pi-\theta)$, and define the equatorial points
\[
  x_s=(\cos(s\delta),\,\sin(s\delta),\,0),\qquad 0\le s\le N.
\]
Consecutive points $x_s$ and $x_{s+1}$ have angular distance $\delta$. For
each $0\le s<N$, take the two rotated copies of $B_d$ just described for the
pair $(x_s,x_{s+1})$, and let $F_d$ be the union of these $2N$ copies. Then
$F_d$ is a finite centrally symmetric subset of $S^2$ that contains
$x_0,\ldots,x_N$, and in particular $x_0=e_1$. Every compatible labelling
$q:F_d\to\Z/d\Z$ takes a single common value $\mu\in\Z/d\Z$ at
$x_0,\ldots,x_N$. Since $N\delta=2\pi/3$, we have $x_0=(1,0,0)$,
$x_{N/2}=(1/2,\sqrt3/2,0)$ and $x_N=(-1/2,\sqrt3/2,0)$, so that
\[
  x_0+x_N-x_{N/2}=0,
\]
and $\{x_0,x_N,-x_{N/2}\}$ is a zero-sum triple in $F_d$. Compatibility gives
$\mu+\mu-\mu=0$, that is, $q(e_1)=\mu=0$. This completes the proof of
\cref{lem:rotation}.\hfill$\square$

\subsection{All moduli up to \texorpdfstring{$k$}{k}}

\begin{proof}[Proof of \cref{thm:all-moduli}]
For each prime power $d>1$, fix a finite centrally symmetric set
$F_d\subseteq S^2$ containing $e_1$ as provided by \cref{lem:rotation}. For
every $k\ge2$, define
\[
  X_k=\bigcup_{\substack{1<d\le k\\d\text{ a prime power}}} F_d.
\]
The sets $X_2\subseteq X_3\subseteq\cdots$ are finite, centrally symmetric
and nested, and each contains $e_1$. Fix $k\ge2$, an integer $m$ with
$2\le m\le k$, and a compatible labelling $q:X_k\to\Z/m\Z$. Write $m$ as a
product of powers of distinct primes, and let $d$ be one of these prime
powers. Then $d\le m\le k$, and hence $F_d\subseteq X_k$. Restricting $q$ to
$F_d$ and reducing its values modulo $d$ yields a compatible
$\Z/d\Z$-labelling of $F_d$, so $q(e_1)\equiv0\pmod d$ by
\cref{lem:rotation}. The prime powers in the factorisation of $m$ are
pairwise coprime and their product is $m$, so the Chinese remainder theorem
gives $q(e_1)=0$ in $\Z/m\Z$.

This proves the first assertion of the theorem, and with it part~(i). For
part~(ii), let $q:X_k\to\Z$ be compatible. For
each $2\le m\le k$, the reduction of $q$ modulo $m$ is a compatible
$\Z/m\Z$-labelling of $X_k$, so $m\mid q(e_1)$; hence $\operatorname{lcm}(2,3,\ldots,k)\mid q(e_1)$. If $q$ is also
nowhere-zero, then $|q(e_1)|\ge\operatorname{lcm}(2,3,\ldots,k)$, and
therefore $\kZ(X_k)\ge\operatorname{lcm}(2,3,\ldots,k)+1$.
\end{proof}

\begin{remark}\label{rem:fixed-k}
For a single value of $k$, fewer sets are needed. If $d$ divides $d'$, then
every compatible $\Z/d\Z$-labelling $q$ of $F_{d'}$ satisfies $q(e_1)=0$:
composing $q$ with the injective homomorphism $\Z/d\Z\to\Z/d'\Z$ given by
multiplication by $d'/d$ yields a compatible $\Z/d'\Z$-labelling of
$F_{d'}$, which vanishes at $e_1$. The set $F_{d'}$ can therefore take the
place of $F_d$ in the proof of \cref{thm:all-moduli}. Hence the union of the
sets $F_{d'}$, where $d'$ runs over the largest powers not exceeding $k$ of
the primes up to $k$, already has the property of $X_k$ stated in the first
sentence of \cref{thm:all-moduli}. For instance,
$F_8\cup F_9\cup F_5\cup F_7$ suffices for every modulus $2\le m\le10$.

For $d=2$ and $d=3$ the construction gives explicit sizes. By
\cref{app:data}, the pairs $(i,j)=(1,5)$ for $d=2$ and $(i,j)=(0,12)$ for
$d=3$ satisfy $u_i\equiv u_j\pmod d$. To check the required angle bound,
put $a=\langle p_0,\nu\rangle^2=(2-\sqrt3)/4$. The rotation angle of $R$
has cosine $(\operatorname{tr}(R)-1)/2=3-2\sqrt3$. Resolving $p_0$ into
its axial and perpendicular components gives
$\cos\theta=a+(1-a)T_{j-i}(3-2\sqrt3)$, where $T_s(\cos t)=\cos(st)$.
Twice applying $T_{2s}=2T_s^2-1$ to $T_1(x)=x$ and to
$T_3(x)=4x^3-3x$, respectively, gives
$-0.27<\cos\theta<-0.26$ for $d=2$ and $0.88<\cos\theta<0.89$ for $d=3$.
Thus $|\cos\theta|<\cos(\pi/(3N))$ for $N=2$ and $N=4$, respectively.
Since $|C|=146$,
the resulting sets satisfy $|F_2|\le4\cdot5\cdot146=2920$ and
$|F_3|\le8\cdot12\cdot146=14016$, and $X_3=F_2\cup F_3$ is a set of fewer
than $17000$ points with $\kZ(X_3)\ge7$. The least number of points of
a finite centrally symmetric subset of $S^2$ with $\kZ\ge7$ is not known.
\end{remark}

\begin{remark}\label{rem:algebraic}
The sets $F_d$ constructed in the proof of \cref{lem:rotation} consist of
points with real algebraic coordinates, and with these sets the same holds
for every $X_k$. Indeed, the vectors $p_r$ and the entries of $R$ lie in the
field $\Q(\gamma)$ of \cref{app:data}, so the points of $B_d$ are algebraic,
and so is $\cos\theta$. The points $x_s$ are algebraic because $\delta$ is a
rational multiple of $\pi$. For $x=x_s$ and $y=x_{s+1}$ the vector $\xi$ is
$\pm(0,0,1)$, and then $h$, $\tau$ and $z$ are algebraic. Finally, a rotation
that takes one pair of algebraic points at angle $\theta$ to another has
algebraic entries, since it takes the basis $(x,y,x\times y)$ to
$(x',y',x'\times y')$.
\end{remark}

\section{A \texorpdfstring{$40$}{40}-point set with \texorpdfstring{$\kmod=4$ and $\kZ=5$}{kappa-mod = 4 and kappa-Z = 5}}
\label{sec:40pts}

In this section we prove \cref{prop:40pts}: we construct a set $P$ of $40$
points, determine its zero-sum triples, and show that $\kmod(P)=4$ and
$\kZ(P)=5$.

\subsection{The set \texorpdfstring{$P$}{P} and its zero-sum triples}

Identify $\R^3$ with $\C\times\R$, and call the second coordinate of a point
its \emph{height}. Let $\omega=e^{2\pi i/5}$, and let $b,c>0$ be given by
\[
  b^2=1-|1-\omega|^{-2}=\frac{5-\sqrt5}{10},\qquad
  c^2=1-|1+\omega|^{-2}=\frac{\sqrt5-1}{2}.
\]
Then $0<b<c<2b$, since $b^2\approx0.2764$, $c^2\approx0.6180$, and
$4b^2=2-2\sqrt5/5>c^2$. For $i\in\Z/5\Z$ and $j\in\Z/10\Z$, set
\[
  \mathbf{h}_i=(\omega^i,0),\qquad
  \mathbf{y}_i=\left(\frac{\omega^i}{1-\omega},\,b\right),\qquad
  \mathbf{x}_j=\left(-\frac{\omega^j}{1+\omega},\,(-1)^j c\right).
\]
By the choice of $b$ and $c$, each of these $20$ vectors has unit norm. They
are distinct, because the vectors of any one height have distinct first
coordinates. No two of them are antipodal: two antipodal vectors would have
opposite heights, so they would be $\mathbf{h}_i$ and $\mathbf{h}_{i'}$, or
$\mathbf{x}_j$ and $\mathbf{x}_{j'}$ with $j-j'$ odd, and in either case
$-1$ would be a power of $\omega$, which is impossible because $\omega$ has
odd order. Let $P\subset S^2$ be the $40$-point centrally symmetric set
consisting of these $20$ vectors and their antipodes.

The definitions give the identities
\begin{equation}\label{eq:15-triples}
\begin{aligned}
  \mathbf{y}_i-\mathbf{y}_{i+1} &= \mathbf{h}_i &&(i\in\Z/5\Z),\\
  \mathbf{x}_j+\mathbf{x}_{j+1} &= -\mathbf{h}_{j\bmod5} &&(j\in\Z/10\Z).
\end{aligned}
\end{equation}
Hence $P$ contains the $15$ zero-sum triples
\[
  \{\mathbf{y}_i,-\mathbf{y}_{i+1},-\mathbf{h}_i\}\quad(i\in\Z/5\Z),\qquad
  \{\mathbf{x}_j,\mathbf{x}_{j+1},\mathbf{h}_{j\bmod5}\}\quad(j\in\Z/10\Z).
\]
We claim that, up to simultaneous negation of the three points, these are all
the zero-sum triples in $P$.

The heights of the points of $P$ lie in $\{0,\pm b,\pm c\}$. Because
$0<b<c<2b$, none of the sums $2b$, $b+c$, $2c$ of two positive heights is
itself a height, so the heights of the three points of a zero-sum triple in
$P$ are $0,0,0$ or $0,\eta,-\eta$ with $\eta\in\{b,c\}$. The first case does
not occur: the ten points $\pm\mathbf{h}_i$ of height $0$ are the vertices of
a regular decagon, and the angle between any two of them is a multiple of
$36^\circ$, hence different from $120^\circ$.

In the second case, let $\{z_0,z_+,z_-\}$ be a zero-sum triple in which
$z_0$, $z_+$, $z_-$ have heights $0$, $\eta$, $-\eta$. Then $z_+$ and $-z_-$
are two points of $P$ of height $\eta$, and their distance is
$\norm{z_++z_-}=\norm{z_0}=1$. The triple $\{-z_0,-z_-,-z_+\}$ leads to the
same unordered pair $\{z_+,-z_-\}$, and this pair determines
$\{z_0,z_+,z_-\}$ up to simultaneous negation. The number of zero-sum
triples with heights $0,\eta,-\eta$, counted up to simultaneous negation, is
therefore at most the number of unordered pairs of points of $P$ of height
$\eta$ at distance $1$.

The points of $P$ of height $b$ are the five points
$\mathbf{y}_i$. They form a regular pentagon of circumradius
$|1-\omega|^{-1}$, whose five sides have length $1$ and whose diagonals have
length $(1+\sqrt5)/2>1$; this gives five pairs. The points of $P$ of height
$c$ are the ten points $\mathbf{x}_{2r}$ and $-\mathbf{x}_{2r+1}$
($0\le r<5$). They form a regular decagon of circumradius
$|1+\omega|^{-1}=1/(2\cos36^\circ)$, in which a chord spanning
$g\cdot36^\circ$ ($1\le g\le5$) has length $\sin(g\cdot18^\circ)/\cos36^\circ$.
This length equals $1$ precisely when $g=3$, because
$\sin54^\circ=\cos36^\circ$, and this gives ten pairs. The $15$ triples
displayed above yield the five sides $\{\mathbf{y}_i,\mathbf{y}_{i+1}\}$ of
the pentagon and the ten pairs of consecutive points in the cyclic sequence
$\mathbf{x}_0,-\mathbf{x}_1,\mathbf{x}_2,-\mathbf{x}_3,\ldots,\mathbf{x}_8,-\mathbf{x}_9$,
and these are all the pairs just counted. Since a pair determines its triple
up to simultaneous negation, $P$ has no further zero-sum triples.

\begin{remark}\label{rem:50pt-subset}
Up to an orthogonal transformation of $\R^3$, the set $P$ is the $50$-point
configuration of \citep[Section~3.1]{Ul26} with five of its $25$ antipodal
pairs removed. That configuration consists of the $30$ vertices of an
icosidodecahedron and of $20$ new points. The vertices lie on six great
circles, ten on each. Fix one of these great circles; the new points are the
points $x\in S^2$ with $\langle x,p\rangle=\langle x,p'\rangle=-1/2$, where
$\{p,p'\}$ runs over the ten pairs of vertices at spherical distance $2\pi/5$
on it. Only the pairs on this one great circle are used, a restriction that
the description in \citep[Section~3.1]{Ul26} does not state; this gives the
set of $50$ points and $40$ zero-sum triples shown in Figure~1 there. In our
coordinates, put
$b'=|1-\omega|^{-1}$, so that $b^2+b'^2=1$, and
\[
  \mathbf{t}_i=\left(-\frac{b}{b'}\cdot\frac{\omega^i}{1-\omega},\,b'\right)
  \qquad(i\in\Z/5\Z).
\]
Put $n=(0,1)$ and $v_i=2b'\mathbf{t}_i-n$.
The twelve points $\pm n,\pm v_i$ form a regular icosahedron.
Indeed, apart from antipodes, the inner products are $\pm1/\sqrt5$.
The pairs with positive inner product are $\{n,v_i\}$,
$\{v_i,v_{i+1}\}$, $\{v_i,-v_{i+2}\}$ and their negatives. These are
edges since the sum of each pair has strictly larger inner product with
its two endpoints than with any other vertex. This accounts for all
$30$ edges of the convex hull, so its faces are equilateral triangles.
The sums of the three displayed types of pairs are respectively
$2b'\mathbf t_i$, $2b'\mathbf y_{i+3}$ and $2b'\mathbf h_{i+3}$.
Thus the normalised edge midpoints are precisely the vertices
$\pm\mathbf{h}_i,\pm\mathbf{y}_i,\pm\mathbf{t}_i$ of an icosidodecahedron.
Those of height $0$ lie on one great circle and form the regular decagon
$\{\pm\mathbf{h}_i\}$. By
\eqref{eq:15-triples}, each $\mathbf{x}_j$ has inner product $-1/2$ with
$\mathbf{h}_{j-1}$ and with $\mathbf{h}_j$, the indices of $\mathbf{h}$ being
read modulo $5$, so the $20$ points $\pm\mathbf{x}_j$ are the new points for
this decagon. The removed pairs are $\pm\mathbf{t}_i$, the vertices of the two
pentagonal faces of the icosidodecahedron parallel to the decagon.
In the zero-based numbering of the
\href{https://github.com/gexahedron/unit-vector-flows/blob/5ede19ae4b4ebf18ee6c2ba4ad9ba21f01ef6fcf/code/counterexample1_50pts.py}{published coordinates},
these pairs are $(3,24),(5,15),(13,17),(14,32),(26,48)$.
\end{remark}

\subsection{Two labellings and the value of \texorpdfstring{$\kmod(P)$}{kappa-mod(P)}}

For a labelling $q$ of $P$, write $h_i=q(\mathbf{h}_i)$,
$y_i=q(\mathbf{y}_i)$, and $x_j=q(\mathbf{x}_j)$. A labelling $q$ of $P$ with
$q(-p)=-q(p)$ for every $p\in P$ is determined by these $20$ values. Every
zero-sum triple in $P$ is one of the $15$ triples above or the negative of
one, so such a labelling is compatible if and only if
\begin{equation}\label{eq:p-eqs}
\begin{aligned}
  h_i &= y_i-y_{i+1} &&(i\in\Z/5\Z),\\
  x_j+x_{j+1} &= -h_{j\bmod5} &&(j\in\Z/10\Z).
\end{aligned}
\end{equation}
Table~\hyperlink{gp:tab:p40-labels}{1} gives a compatible nowhere-zero
$\Z/4\Z$-labelling and a nowhere-zero $5$-labelling of $P$. In each row the five listed values
$x_0,\ldots,x_4$ are repeated as $x_5,\ldots,x_9$, and the map is extended to
the antipodes by $q(-p)=-q(p)$.

\begin{table}[htbp]
\hypertarget{gp:tab:p40-labels}{}%
\centering\small
\begin{tabular}{llll}
\toprule
Values in & $(h_0,\ldots,h_4)$ & $(y_0,\ldots,y_4)$ & $(x_0,\ldots,x_4)$\\
\midrule
$\Z/4\Z$ & $(1,2,2,2,1)$ & $(2,1,3,1,3)$ & $(2,1,1,1,1)$\\
$\Z$ & $(1,1,3,-3,-2)$ & $(4,3,2,-1,2)$ & $(-2,1,-2,-1,4)$\\
\bottomrule
\end{tabular}
\caption{\raggedright A compatible nowhere-zero $\Z/4\Z$-labelling and a
nowhere-zero $5$-labelling of $P$; in both rows
$x_{j+5}=x_j$.}\label{tab:p40-labels}
\par\vspace{1.2\baselineskip}
\end{table}
\ifnum\value{table}=1\relax\else
  \PackageError{graph-puzzles}{Check references to tab:p40-labels}{}\fi

Both rows satisfy \eqref{eq:p-eqs}, so $\kmod(P)\le4$ and $\kZ(P)\le5$. The
set $P$ has no compatible nowhere-zero $\Z/2\Z$-labelling, since the three
labels on a zero-sum triple would have the nonzero sum $1+1+1$. It has no
compatible nowhere-zero $\Z/3\Z$-labelling either: the condition
$h_i=y_i-y_{i+1}\ne0$ would make $(y_0,\ldots,y_4)$ a proper $2$-colouring
of a $5$-cycle by the two nonzero elements of $\Z/3\Z$, and an odd cycle has
no proper $2$-colouring. Therefore $\kmod(P)=4$.

\subsection{The value of \texorpdfstring{$\kZ(P)$}{kappa-Z(P)}}

It remains to show that $P$ has no nowhere-zero $4$-labelling. Suppose, for a
contradiction, that $P$ admits a compatible integer labelling with all values
in $D=\{\pm1,\pm2,\pm3\}$. We first replace the ten values $x_j$ by five
integers $a_i$ and one integer $e$, and then examine the possible values of
$|e|$.

Summing $h_i=y_i-y_{i+1}$ over $i\in\Z/5\Z$ gives $\sum_{i=0}^4 h_i=0$, and
summing $x_j+x_{j+1}=-h_{j\bmod5}$ over $j\in\Z/10\Z$ then yields
$\sum_{j=0}^9 x_j=0$. The equations in the second line of \eqref{eq:p-eqs}
with indices $j$ and $j+5$ have the same right-hand side, and subtracting
them gives
\[
  (x_{j+1}-x_{j+6})=-(x_j-x_{j+5}),
\]
so $x_j-x_{j+5}=(-1)^j(x_0-x_5)$. Summing over $0\le j<5$ yields
\[
  x_0-x_5=\sum_{j=0}^4(x_j-x_{j+5})\equiv\sum_{j=0}^9 x_j=0\pmod2.
\]
Hence $x_j-x_{j+5}$ is even for every $j$, and the numbers
$e=\tfrac12(x_0-x_5)$ and $a_i=\tfrac12(x_i+x_{i+5})$ ($i\in\Z/5\Z$) are
integers. They satisfy $x_j=a_{j\bmod5}+(-1)^j e$, and consequently
\[
  \sum_{i=0}^4 a_i=0,\qquad a_i\pm e\in D,\qquad a_i+a_{i+1}=-h_i\in D.
\]
From $|a_i|+|e|=\max(|a_i+e|,|a_i-e|)\le3$ we have $|e|\le3$. We show that
each of the four possible values of $|e|$ leads to a contradiction.

Suppose first that $|e|=3$. Then every $a_i$ vanishes, contradicting
$a_i+a_{i+1}=-h_i\ne0$.

Suppose next that $|e|=1$. Then $a_i\pm1\in D$ forces $a_i\in\{0,\pm2\}$.
Every sum $a_i+a_{i+1}\in D$ is even and therefore equals $\pm2$. The sum of
five numbers in $\{\pm2\}$ is nonzero, contradicting $\sum_i(a_i+a_{i+1})=0$.

Suppose now that $|e|=2$. Then $a_i\pm2\in D$ forces $a_i\in\{0,\pm1\}$.
Because $\sum_i a_i=0$, the values $+1$ and $-1$ occur equally often among
the $a_i$, so the number of zeros is odd. No two zeros are adjacent on the
$5$-cycle, since $a_i+a_{i+1}\ne0$, and this allows at most two zeros. Hence
there is exactly one zero. Removing it leaves a path on four vertices that
carries two values $+1$ and two values $-1$, so some $+1$ is adjacent to a
$-1$, contradicting $a_i+a_{i+1}\ne0$.

Suppose finally that $e=0$. Then $a_i=x_i\in D$, $\sum_{i=0}^4 a_i=0$, and
$a_i+a_{i+1}\in D$. After negating all five entries if necessary, at most two
of them are positive. The entries sum to zero, so at least one is positive;
and a single positive entry is at most $3$, while four negative entries sum
to at most $-4$. Hence exactly two entries are positive. Denote the positive
entries by $r,s$ and the negative entries by $-u,-v,-w$, with
$r,s,u,v,w\in\{1,2,3\}$ and $r+s=u+v+w\ge3$.

If the two positive entries are adjacent, then $r+s\in D$ gives $r+s\le3$.
Hence $r+s=3$, so that $\{r,s\}=\{1,2\}$ and $u=v=w=1$. The positive entry
equal to $1$ is then adjacent to an entry $-1$, a contradiction.

Otherwise the two positive entries are non-adjacent, and we may name the
negative entries so that the five entries are $(r,-u,s,-v,-w)$ in cyclic
order. Then
\[
  u=r+s-v-w,\qquad v+w\le3,\qquad u\notin\{r,s\},\quad v\ne s,\quad w\ne r.
\]
If $v=w=1$, then $r,s\ge2$, as $w\ne r$ and $v\ne s$. Setting either of
$r,s$ equal to $2$ makes $u$ equal to the other, while $r=s=3$ gives $u=4$;
both are impossible. In the remaining case $\{v,w\}=\{1,2\}$. Reversing the
cyclic order exchanges $r$ with $s$ and $v$ with $w$, so we may assume $v=1$
and $w=2$. Then $s\ne1$, and $s=3$ would give $u=r$, so $s=2$ and $u=r-1$.
Since $u>0$ and $r\ne2$, we must have $r=3$ and $u=2=s$, which is again
impossible.

All four cases lead to a contradiction. Hence $P$ has no nowhere-zero
$4$-labelling, and $\kZ(P)=5$.\hfill$\square$

\Needspace{5\baselineskip}
\section{Sets with bounded \texorpdfstring{$\kmod$}{kappa-mod} and unbounded \texorpdfstring{$\kZ$}{kappa-Z}}\label{sec:gap}

In this section we prove \cref{thm:unbounded-gap}. The sets $A_n$ are built
by attaching rotated copies of the set $F_3$ of \cref{lem:rotation}. The
following lemma attaches one copy at a prescribed point in such a way that
every zero-sum triple of the union lies in one of the two parts.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:gluing}
Let $A,F\subset S^2$ be finite centrally symmetric subsets with $r\in A$ and
$e_1\in F$. Then there exists a rotation $T\in\SO(3)$ with $Te_1=r$ such that
$A\cap TF=\{\pm r\}$ and every zero-sum triple in $A\cup TF$ is contained
either in $A$ or in $TF$.
\end{lemma}
\begin{proof}
Fix a rotation $T_0\in\SO(3)$ with $T_0e_1=r$. For $\alpha\in[0,2\pi)$, let
$S_\alpha\in\SO(3)$ denote the rotation by the angle $\alpha$ about the
axis $\R r$, and put $T_\alpha=S_\alpha T_0$, so that $T_\alpha e_1=r$. We
show that all but finitely many angles $\alpha$ give a rotation $T=T_\alpha$
with the required properties. The argument rests on one observation: if
$z\in\R^3\setminus\R e_1$, then $T_0z\notin\R r$, so the points $T_\alpha z$
with $\alpha\in[0,2\pi)$ are pairwise distinct, and $T_\alpha z$ equals a
given vector for at most one angle $\alpha$.

Since $T_\alpha(\pm e_1)=\pm r$, the equality $A\cap T_\alpha F=\{\pm r\}$
holds unless $T_\alpha x=a$ for some $x\in F\setminus\{\pm e_1\}$ and some
$a\in A$. By the observation, each such pair $(x,a)$ excludes at most one
angle.

Assume now that $A\cap T_\alpha F=\{\pm r\}$, and consider a zero-sum triple
in $A\cup T_\alpha F$ that is contained neither in $A$ nor in $T_\alpha F$.
It contains a point $a\in A\setminus\{\pm r\}$ and a point $T_\alpha x$ with
$x\in F\setminus\{\pm e_1\}$. If its third point is a point $a'$ of $A$,
then $T_\alpha x=-a-a'$, and each such triple $(x,a,a')$ excludes at most one
angle. If its third point is $T_\alpha y$ with $y\in F$, then
$T_\alpha(x+y)=-a$. When $x+y\notin\R e_1$, each such triple $(x,y,a)$
excludes at most one angle. When $x+y\in\R e_1$, the vector $T_\alpha(x+y)$
lies on the axis $\R r$, whereas $-a$ is a unit vector different from
$\pm r$, so the equation holds for no angle.

Because $A$ and $F$ are finite, only finitely many angles
$\alpha\in[0,2\pi)$ are excluded, and any other angle yields the desired
rotation $T=T_\alpha$.
\end{proof}

\begin{proof}[Proof of \cref{thm:unbounded-gap}]
Let $F=F_3\subset S^2$ be a finite centrally symmetric set containing $e_1$
as provided by \cref{lem:rotation} with $d=3$. By \cref{lem:finiteness}, $F$
admits a compatible nowhere-zero integer labelling. Let $\ell$ be a prime
greater than the absolute values of all its labels. Reducing modulo $\ell$
yields a compatible nowhere-zero labelling $f:F\to\Z/\ell\Z$, and after
multiplying $f$ by the inverse of $f(e_1)$ in the field $\Z/\ell\Z$ we may
assume $f(e_1)=1$.

We construct a nested sequence $A_0\subseteq A_1\subseteq\cdots$ of finite
centrally symmetric subsets of $S^2$ recursively, starting with
$A_0=\{\pm e_1\}$. Given $A_n$, list its antipodal pairs as
$\{\pm r_1\},\ldots,\{\pm r_s\}$ and set $E_0=A_n$. For $i=1,\ldots,s$ in
turn, \cref{lem:gluing}, applied to $E_{i-1}$ and $F$ at the point $r_i$,
provides a rotation $T_i\in\SO(3)$ with $T_i e_1=r_i$ such that
$E_{i-1}\cap T_i F=\{\pm r_i\}$ and every zero-sum triple of
$E_i:=E_{i-1}\cup T_i F$ is contained in $E_{i-1}$ or in $T_i F$. Set
$A_{n+1}=E_s$.

We first show by induction on $n$ that $A_n$ has a compatible nowhere-zero
$\Z/\ell\Z$-labelling, so that $\kmod(A_n)\le\ell$. For $A_0$ we take
$q(\pm e_1)=\pm1$. For the inductive step it suffices to extend a compatible
nowhere-zero labelling $q:E_{i-1}\to\Z/\ell\Z$ to $E_i=E_{i-1}\cup T_i F$,
for each $1\le i\le s$. We set $q(T_i x)=q(r_i)f(x)$ for $x\in F$. At
$x=\pm e_1$ this gives $\pm q(r_i)=q(\pm r_i)$, in agreement with the given
values on $E_{i-1}\cap T_iF$. The extension is nowhere-zero because
$\Z/\ell\Z$ is a field. It is compatible because every zero-sum triple of
$E_i$ lies in $E_{i-1}$ or in $T_i F$, and on $T_iF$ the map
$q\circ T_i=q(r_i)f$ is a scalar multiple of the compatible labelling $f$.
After $s$ steps we obtain a compatible nowhere-zero $\Z/\ell\Z$-labelling of
$A_{n+1}$.

Next we show by induction on $n$ that every compatible integer labelling
$q:A_n\to\Z$ satisfies $3^n\mid q(e_1)$. For $n=0$ there is nothing to prove.
Let $q:A_{n+1}\to\Z$ be compatible, and let $r_1,\ldots,r_s$ and
$T_1,\ldots,T_s$ be as in the construction of $A_{n+1}$ from $A_n$. For each
$i=1,\ldots,s$, the set $T_iF$ is contained in $A_{n+1}$, and the map
$x\mapsto q(T_i x)\bmod 3$ is a compatible $\Z/3\Z$-labelling of $F$, so
$q(r_i)=q(T_i e_1)\equiv0\pmod 3$ by \cref{lem:rotation}. As
$q(-r_i)=-q(r_i)$, it follows that $3\mid q(r)$ for every $r\in A_n$. Thus $r\mapsto q(r)/3$ is a compatible integer labelling of
$A_n$. By the induction hypothesis, $3^n\mid q(e_1)/3$, and hence
$3^{n+1}\mid q(e_1)$.

Now let $q$ be a compatible nowhere-zero integer labelling of $A_n$. The
nonzero integer $q(e_1)$ is divisible by $3^n$, so $|q(e_1)|\ge3^n$ and
therefore $\kZ(A_n)\ge3^n+1$. Finally, since
$A_0\subseteq A_1\subseteq\cdots$, restriction gives
$\kmod(A_0)\le\kmod(A_1)\le\cdots\le\ell$, so the integer sequence
$\kmod(A_n)$ is eventually constant, while $\kZ(A_n)\to\infty$.
\end{proof}

\appendix
\section{The configuration \texorpdfstring{$C$}{C} and the rotation \texorpdfstring{$R$}{R}}\label{app:data}

This appendix gives the vectors $p_0,\ldots,p_{72}$ and the rotation
$R\in\SO(3)$ used in the proof of \cref{lem:rotation}, together with a
recurrence for the rows $u_n$. Put
\[
  \gamma=\sqrt{\sqrt3-1},\qquad \sigma=\gamma^2=\sqrt3-1,
\]
so that $\gamma^4=2-2\gamma^2$ and $\sigma^2=2-2\sigma$. The polynomial
$x^4+2x^2-2$ is Eisenstein at $2$, so $1,\gamma,\gamma^2,\gamma^3$ form
a basis of the quartic field $\Q(\gamma)$. Each identity stated in this
appendix is verified by a finite computation in exact arithmetic, in
$\Q(\gamma)$ by means of $\gamma^4=2-2\gamma^2$ or in $\Z^{18}$.

\subsection{The initial vectors}

Table~\hyperlink{gp:tab:init-dirs}{2} lists the scaled coordinates $6p_i$ for
nine of the $18$ initial vectors. In each row, interchanging the $y$- and
$z$-coordinates produces $6p_j$, where $j$ is the second index of the row.
In particular, $6p_0=(0,3,3+3\sigma)=(0,3,3\sqrt3)$, so
$p_0=(0,1/2,\sqrt3/2)$.

\begin{table}[htbp]
\hypertarget{gp:tab:init-dirs}{}%
\centering\small
\begin{tabular}{rr@{\hspace{1.4em}}rrr}
\toprule
$i$ & $j$ & $x$ & $y$ & $z$\\
\midrule
$0$ & $1$ & $0$ & $3$ & $3+3\sigma$\\
$2$ & $3$ & $6\gamma^3$ & $-6+6\sigma$ & $6\sigma$\\
$4$ & $5$ & $2\gamma+2\gamma^3$ & $-4-\sigma$ & $3\sigma$\\
$6$ & $9$ & $4\gamma-2\gamma^3$ & $-3-3\sigma$ & $5-4\sigma$\\
$7$ & $8$ & $4\gamma-2\gamma^3$ & $-2-2\sigma$ & $-6\sigma$\\
$10$ & $11$ & $4\gamma+4\gamma^3$ & $-3+3\sigma$ & $-1+2\sigma$\\
$12$ & $14$ & $6\gamma-6\gamma^3$ & $3-12\sigma$ & $3-3\sigma$\\
$13$ & $15$ & $6\gamma-6\gamma^3$ & $3-9\sigma$ & $9-6\sigma$\\
$16$ & $17$ & $6\gamma$ & $3-3\sigma$ & $3$\\
\bottomrule
\end{tabular}
\caption{\raggedright Scaled initial vectors $6p_i\in\Q(\gamma)^3$. Swapping the
$y$- and $z$-coordinates gives $6p_j$.}\label{tab:init-dirs}
\end{table}
\ifnum\value{table}=2\relax\else
  \PackageError{graph-puzzles}{Check references to tab:init-dirs}{}\fi

\subsection{The signed sums}

The $55$ remaining vectors $p_{18},\ldots,p_{72}$ are defined successively by
the signed sums below, read row by row. Expansion in $\Q(\gamma)$ gives
$\norm{6p_r}^2=36$ for every $0\le r\le72$, so every $p_r$ lies on $S^2$.
Writing each coordinate in the basis above gives $146$ different
coefficient lists for the vectors $\pm6p_r$.
\begin{center}
\mbox{\small$\begin{array}{@{}l@{\quad}l@{\quad}l@{\quad}l@{}}
p_{18}=p_{2}-p_{0}, & p_{19}=p_{3}-p_{1}, & p_{20}=p_{12}-p_{2}, & p_{21}=p_{14}-p_{3},\\
p_{22}=p_{16}-p_{4}, & p_{23}=p_{17}-p_{5}, & p_{24}=p_{13}-p_{18}, & p_{25}=p_{15}-p_{19},\\
p_{26}=p_{22}+p_{7}, & p_{27}=p_{22}+p_{18}, & p_{28}=p_{23}+p_{8}, & p_{29}=p_{23}+p_{19},\\
p_{30}=p_{24}+p_{11}, & p_{31}=p_{24}+p_{15}, & p_{32}=p_{25}+p_{10}, & p_{33}=p_{25}+p_{13},\\
p_{34}=p_{26}+p_{13}, & p_{35}=p_{27}+p_{20}, & p_{36}=p_{28}+p_{15}, & p_{37}=p_{29}+p_{21},\\
p_{38}=p_{31}-p_{3}, & p_{39}=p_{33}-p_{2}, & p_{40}=p_{34}-p_{19}, & p_{41}=p_{35}-p_{4},\\
p_{42}=p_{36}-p_{18}, & p_{43}=p_{37}-p_{5}, & p_{44}=p_{38}+p_{17}, & p_{45}=p_{38}+p_{28},\\
p_{46}=p_{39}+p_{26}, & p_{47}=p_{40}+p_{7}, & p_{48}=p_{41}-p_{3}, & p_{49}=p_{42}+p_{8},\\
p_{50}=p_{43}-p_{2}, & p_{51}=p_{44}+p_{41}, & p_{52}=p_{44}+p_{43}, & p_{53}=p_{47}+p_{15},\\
p_{54}=p_{48}+p_{34}, & p_{55}=p_{49}+p_{13}, & p_{56}=p_{50}+p_{36}, & p_{57}=p_{53}-p_{32},\\
p_{58}=p_{54}+p_{46}, & p_{59}=p_{54}+p_{51}, & p_{60}=p_{55}-p_{30}, & p_{61}=p_{56}+p_{45},\\
p_{62}=p_{56}+p_{52}, & p_{63}=p_{57}-p_{6}, & p_{64}=p_{58}+p_{2}, & p_{65}=p_{58}+p_{44},\\
p_{66}=p_{59}+p_{39}, & p_{67}=p_{60}-p_{9}, & p_{68}=p_{61}+p_{3}, & p_{69}=p_{61}+p_{44},\\
p_{70}=p_{62}+p_{38}, & p_{71}=p_{64}-p_{57}, & p_{72}=p_{68}-p_{60}. &
\end{array}$}
\end{center}

\subsection{The rotation \texorpdfstring{$R$}{R} and the matrix \texorpdfstring{$M$}{M}}

Define the matrix
\[
  R=\begin{pmatrix}
    1-2\sigma & -\gamma^3 & -\gamma^3\\
    \gamma^3 & 1-\sigma & -\sigma\\
    \gamma^3 & -\sigma & 1-\sigma
  \end{pmatrix}.
\]
The relations $\gamma^4=2-2\sigma$ and $\sigma^2=2-2\sigma$ give
$R^{\mathsf T}R=I$, $\det R=1$,
$\operatorname{tr}(R)=3-4\sigma=7-4\sqrt3$, and
$R(0,1,-1)^{\mathsf T}=(0,1,-1)^{\mathsf T}$. Thus $R$ is a rotation about
the axis $\R(0,1,-1)$.

The rotation $R$ acts on the $18$ initial vectors as follows:
\[
\mbox{\small$\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
Rp_0=-p_{17}, & Rp_1=-p_{16}, & Rp_2=-p_{59},\\
Rp_3=-p_{62}, & Rp_4=-p_{63}, & Rp_5=-p_{67},\\
Rp_6=p_{52}, & Rp_7=p_{71}, & Rp_8=p_{72},\\
Rp_9=p_{51}, & Rp_{10}=-p_{56}, & Rp_{11}=-p_{54},\\
Rp_{12}=p_{69}, & Rp_{13}=p_{70}, & Rp_{14}=p_{65},\\
Rp_{15}=p_{66}, & Rp_{16}=p_{38}, & Rp_{17}=p_{39}.
\end{array}$}
\]

The $18\times18$ integer matrix $M$ of \eqref{eq:prop}, with rows and columns
indexed from $0$ to $17$, is formed as follows. Start with the $18$ standard
basis row vectors $w_0,\ldots,w_{17}\in\Z^{1\times18}$, and define
$w_{18},\ldots,w_{72}$ by applying the $55$ signed sums above to these rows,
so that $q(Tp_r)=w_rv(T)$ for every $r$ in the setting of
\cref{sec:rotation}. Row $i$ of $M$ is $\pm w_r$, with $r$ and the sign taken
from the identity $Rp_i=\pm p_r$ listed above. The rows
$u_n=(1,0,\ldots,0)M^n$, $0\le n\le8$, satisfy
\[
  u_8=2u_0-21u_1-57u_2-45u_3+11u_4+57u_5+45u_6+9u_7.
\]
Multiplying on the right by $M^n$ extends this recurrence to all $n\ge0$.
Hence every $u_n$ lies in the $\Z$-span of $u_0,\ldots,u_7$, so modulo $d$
there are at most $d^8$ distinct rows $u_n$, which sharpens the bound
$j\le d^{18}$ of \cref{sec:rotation} to $j\le d^8$.
The characteristic polynomial of the recurrence is
\[
  (\lambda-1)(\lambda+1)^2(\lambda+2)
  (\lambda^4-12\lambda^3-10\lambda^2-12\lambda+1),
\]
and its quartic factor is the minimal polynomial over $\Q$ of the two
non-real eigenvalues of $R$. Indeed, either such eigenvalue $\lambda$
satisfies $\lambda+\lambda^{-1}=6-4\sqrt3$. Eliminating $\sqrt3$
gives the quartic. Moreover, $\Q(\lambda)$ contains $\Q(\sqrt3)$,
and $\lambda$ has degree two over this real field since it is non-real
and satisfies the displayed quadratic relation.
Modulo $2$ the first row congruent to an earlier
one is $u_5\equiv u_1$; modulo $3$ it is $u_{12}\equiv u_0$.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}
\raggedright

\endgroup
\end{document}